\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\D}{\mathbb{D}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\dom}{\mathcal{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ph}{\widehat P}
\newcommand{\Qh}{\widehat Q}
\newcommand{\Fh}{\widehat F}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\interior}{int}
\newcommand{\zenododoi}{10.5281/zenodo.25551320}
\setlist{itemsep=2pt,topsep=4pt}

\title{A computer-assisted proof that Bloch's constant is at least $0.471$}
\author{Junhui Choi\thanks{Independent researcher. This work was produced with the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The certificate and the programs are available at \href{https://doi.org/\zenododoi}{doi:\zenododoi}.}}
\date{23 December 2026 \quad (version 1, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={A computer-assisted proof that Bloch's constant is at least 0.471}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
For a holomorphic function $F$ on the unit disc with $F'(0)=1$ let $\beta(F)$ be the supremum of the radii of open discs onto which $F$ maps some subdomain bijectively. Bloch's constant $B$ is the infimum of $\beta(F)$ over all such $F$. The paper gives a computer-assisted proof that $B\ge0.471$. The largest lower bound found in a literature search on 23 December 2026 was $0.458$ (Zeng, December 2026, with a Lean proof), and the known upper bounds are slightly below $0.47186$. Several earlier improvements classify functions by Taylor coefficients of $F'$. Here a function with small $\beta(F)$ is studied through the singular points of its inverse on the boundary of an empty disc. When the positions of these points are fixed, the remaining conditions are convex, and a contradiction can be certified by finitely many nonnegative multipliers. The space of positions is divided into boxes with $888\,653$ leaves in total, each with its own multipliers. Two rigorous programs that were written separately check all of them, and a third program in quadruple precision agrees. The proof, the certificate, the programs and the text were produced by an AI system, Claude Opus 5.6, in a project initiated and directed by the author, who has no mathematical training beyond school level and has not checked the mathematical argument. The result has not been peer reviewed, and it has not been formalized in a proof assistant.
\end{abstract}

\section{Introduction}

Let $\D$ be the open unit disc and let $D(w,r)$ be the open disc with centre $w$ and radius $r$. Let $F$ be holomorphic in $\D$ with $F'(0)=1$. A disc $D(w,r)$ is called a \emph{univalent disc} of $F$ if some domain $\Omega\subset\D$ is mapped bijectively onto it by $F$. Let $\beta(F)$ be the supremum of the radii of the univalent discs of $F$. \emph{Bloch's constant} is $B=\inf_F\beta(F)$. Its exact value is not known. Rettinger~\cite{Rettinger} proved that $B$ is a computable number, so in principle it can be approximated with any accuracy. Table~\ref{tab:bounds} lists the explicit bounds that are relevant here.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
& bound & source & status \\ \midrule
lower & $\sqrt3/4=0.433012\ldots$ & Ahlfors 1938 \cite{Ahlfors} & journal \\
      & $\sqrt3/4+10^{-14}$ & Bonk 1990 \cite{Bonk} & journal \\
      & $\sqrt3/4+2\cdot10^{-4}$ & Chen, Gauthier 1996 \cite{ChenGauthier} & journal \\
      & $\sqrt3/4+3\cdot10^{-4}$ & Xiong 1998 \cite{Xiong} & journal \\
      & $0.448312\ldots$ & Wikstr\"om, August 2026 \cite{Wikstrom} & preprint \\
      & $0.44841271$ & Tanaka, December 2026 \cite{Tanaka} & Lean, registered \\
      & $0.452015$ & Du, December 2026 \cite{Du} & Lean, registered \\
      & $0.4528$ & Zeng, December 2026 \cite{Zeng} & Lean, registered \\
      & $0.4530$ & Tiruviluamala, December 2026 \cite{Tiru} & certificate \\
      & $0.458$ & Zeng, December 2026 \cite{Zeng458} & Lean \\
      & $0.471$ & this paper & certificate \\ \midrule
upper & $0.4718616\ldots$ & Ahlfors, Grunsky 1937 \cite{AG} & journal \\
      & $0.471861652113$ & Zhang, October 2026 \cite{Zhang} & preprint, Lean \\
      & $0.47185675$ & Gu, December 2026 \cite{Gu} & certificate \\
      & $0.4718564447$ & Wright, December 2026 \cite{Wright} & certificate \\ \bottomrule
\end{tabular}
\caption{Bounds for Bloch's constant, collected from the cited papers and from the public table~\cite{OPT}. ``Registered'' means registered with the Palomar registry of Lean proofs. ``Certificate'' means that a certificate which can be checked by a computer is available, but neither a journal publication nor a Lean proof. Ahlfors and Grunsky conjectured that their value is the exact one; according to Zhang's preprint it is not. The main theorems of that preprint, among them an upper bound that is $1.3\cdot10^{-9}$ below the Ahlfors--Grunsky value, are also formalized in Lean. The public table also contains two small improvements of Zhang's bound, by K. Feng and by Z. Sparks (December 2026). A slightly smaller upper bound, $0.471856428$, is claimed in an archive of S. Iordanis~\cite{Iordanis}; it depends on the results of Gu and Wright. Xiong's bound is quoted from~\cite{Wikstrom}. The results from 2026 were not checked for this paper.}
\label{tab:bounds}
\end{table}

\begin{theorem}\label{thm:main}
$B\ge\dfrac{471}{1000}$.
\end{theorem}

\paragraph{Structure of the proof.} By Landau's normalization (Section~\ref{sec:norm}) it is enough to consider a class $\B$ of functions $G$ with a pointwise bound for $G'$. Suppose that $\beta(G)<\rho=0.471$ for some $G\in\B$.
\begin{enumerate}
\item There is an open disc on which the inverse of $G$ is defined, whose radius is less than $\rho$, and whose boundary contains singular points of the inverse with $0$ in their convex hull (Section~\ref{sec:sing}). Such a point is the image of a critical point, or it is reached along a path that leaves the disc $|z|<0.66$ (Section~\ref{sec:types}).
\item If the positions of these points are fixed, all conditions on $G$ are convex. The statement that no such $G$ exists can then be proved with nonnegative multipliers as in linear programming (Section~\ref{sec:cert}).
\item The positions form a bounded set in a space of low dimension. It is covered by finitely many boxes, and each box gets its own multipliers (Sections~\ref{sec:const}--\ref{sec:caseone}). If the singular points are concentrated near two opposite directions, the conditions from three points are too weak. Then a second empty disc with a different centre is used (Section~\ref{sec:caseone}).
\end{enumerate}
Section~\ref{sec:comp} describes the computation, Section~\ref{sec:prior} the relation to earlier work, and Section~\ref{sec:ai} the use of AI. The appendices describe the certificate files.

Angles in boxes are integers in units of $360^\circ/2^{18}$. When an integer is given in these units, we write $\langle n\rangle=n\cdot360^\circ/2^{18}$.

\section{Normalization}\label{sec:norm}

Let $\B$ be the set of all functions $G$ that are holomorphic in a neighbourhood of the closed unit disc and satisfy
\[
G(0)=0,\qquad G'(0)=1,\qquad (1-|z|^2)\,|G'(z)|\le1\quad(z\in\D).
\]
For $G\in\B$ we write $f=G'=1+\sum_{k\ge1}a_kz^k$.

\begin{lemma}[Landau \cite{Landau}]\label{lem:landau}
If $\beta(G)\ge\rho$ for all $G\in\B$, then $B\ge\rho$.
\end{lemma}

\begin{proof}
Let $F'(0)=1$ and $0<s<1$, and put $F_s(z)=F(sz)/s$. This function is holomorphic in a neighbourhood of the closed disc, and $F_s'(0)=1$. If $F_s$ maps $\Omega$ bijectively onto $D(w,r)$, then $F$ maps $s\Omega$ bijectively onto $D(sw,sr)$. So $\beta(F)\ge s\,\beta(F_s)$. Let $A=\max(1-|z|^2)|F_s'(z)|\ge1$ be attained at $z_0\in\D$, let $\varphi(z)=(z+z_0)/(1+\bar z_0z)$, and put
\[
G=\frac{F_s\circ\varphi-F_s(z_0)}{F_s'(z_0)\,\varphi'(0)} .
\]
Since $|F_s'(z_0)\varphi'(0)|=A$ and $(1-|z|^2)|\varphi'(z)|=1-|\varphi(z)|^2$, we have $G\in\B$ and $\beta(G)=\beta(F_s)/A$. Hence $\beta(F)\ge sA\,\beta(G)\ge s\rho$. Let $s\to1$.
\end{proof}

\begin{lemma}\label{lem:coeff}
Let $G\in\B$. Then $a_1=0$, $|a_2|\le1$ and
\[
|a_k|\le B_k:=\Bigl(\frac{k+2}k\Bigr)^{k/2}\,\frac{k+2}2\le\frac e2\,(k+2)\qquad(k\ge1),
\]
where $e$ is Euler's number.
\end{lemma}

\begin{proof}
From $(1-|z|^2)^2|f(z)|^2\le1$ we get $1+2\Re(a_1z)+O(|z|^2)\le1+O(|z|^2)$ in every direction, so $a_1=0$. Then $1+2\Re(a_2z^2)+O(|z|^3)\le(1-|z|^2)^{-2}=1+2|z|^2+O(|z|^4)$, so $|a_2|\le1$. Cauchy's inequality gives $|a_k|\le r^{-k}/(1-r^2)$ for $0<r<1$. The right-hand side is smallest for $r^2=k/(k+2)$, where it equals $B_k$. Finally $(1+2/k)^{k/2}\le e$.
\end{proof}

From now on $\rho=471/1000$, and we assume that there is a $G\in\B$ with
\begin{equation}\label{eq:assume}
\beta(G)<\rho .
\end{equation}
The goal is a contradiction.

\section{Bonk's distortion theorem}

\begin{theorem}[Bonk \cite{Bonk}]\label{thm:bonk}
If $G\in\B$ and $|z|\le1/\sqrt3$, then
\[
\Re G'(z)\ \ge\ \frac{1-\sqrt3\,|z|}{(1-|z|/\sqrt3)^3}.
\]
\end{theorem}

The following proof is included so that the paper does not depend on a source that we could not open.

\begin{proof}
After a rotation $z=x\in(0,1/\sqrt3\,]$. Put $a=1/\sqrt3$, $c=a/(1+a^2)=\sqrt3/4$ and $\Delta=D(c,c)$. The closure of $\Delta$ is contained in $\D$, and $0\in\partial\Delta$. On $\partial\Delta$ we have $|z|^2=2c\Re z$ and therefore
\[
|1-az|^2=1-2a(1-ac)\Re z=1-2c\Re z=1-|z|^2 .
\]
So $g(z)=f(z)(1-az)^2$ satisfies $|g|\le1$ on $\partial\Delta$ and hence in $\Delta$. By Lemma~\ref{lem:coeff}, $g(0)=1$ and $g'(0)=-2a\ne0$. In particular $g$ is not constant and $|g|<1$ in $\Delta$. Consider in $\Delta$ the harmonic functions
\[
u=\Re\frac{1+g}{1-g}>0,\qquad v=\frac1a\Bigl(\Re\frac1z-\frac1{2c}\Bigr).
\]
The function $v$ vanishes on $\partial\Delta\setminus\{0\}$. Near $0$ the function $\frac{1+g}{1-g}-\frac1{az}$ is holomorphic, so $u-v$ extends continuously to $0$. At every point of $\partial\Delta$ the lower limit of $u-v$ is nonnegative; at $0$ this follows by approaching along $\partial\Delta$. By the minimum principle $u\ge v$ in $\Delta$. At $z=x$ put
\[
T=v(x)=\frac{2a-(1+a^2)x}{2a^2x}>0 .
\]
The set of $w$ in the closed unit disc with $\Re\frac{1+w}{1-w}\ge T$ is a disc with diameter $[\frac{T-1}{T+1},1]$, without the point $1$. Hence
\[
\Re f(x)=\frac{\Re g(x)}{(1-ax)^2}\ge\frac{T-1}{(T+1)(1-ax)^2}=\frac{2a-(1+3a^2)x}{\bigl(2a-(1-a^2)x\bigr)(1-ax)^2}=\frac{1-\sqrt3\,x}{(1-x/\sqrt3)^3}.\qedhere
\]
\end{proof}

We use two consequences.
\begin{enumerate}[label=(\alph*)]
\item If $|z|<1/\sqrt3$, then $f(z)\ne0$.
\item $G$ is injective in $D(0,1/\sqrt3)$, and the image contains $D(0,\sqrt3/4)$.
\end{enumerate}
For (b), note that $\Re f>0$ in the convex domain $D(0,1/\sqrt3)$, so $G$ is injective there. If $|z|=1/\sqrt3$, then
\[
|G(z)|\ge\int_0^{1/\sqrt3}\Re f(tz/|z|)\,dt\ge\int_0^{1/\sqrt3}\frac{1-\sqrt3\,t}{(1-t/\sqrt3)^3}\,dt=\frac{\sqrt3}4 .
\]
The image is an open set that contains $0$, and its boundary is contained in $G(\{|z|=1/\sqrt3\})$.

\section{Singular points and empty discs}\label{sec:sing}

Call $c\in\C$ \emph{admissible} if there are $r>|c|$ and a holomorphic function $h:D(c,r)\to\D$ with $G\circ h=\mathrm{id}$ and $h(0)=0$. Let $\U$ be the set of admissible $c$, and let $d(c)$ be the supremum of the numbers $r$ that occur.

\begin{itemize}
\item If two discs contain $0$, their intersection is connected, and the corresponding functions $h$ agree on it, because both are the local inverse of $G$ near $0$. So there is one function $h_c:D(c,d(c))\to\D$.
\item The function $h_c$ is injective, so $D(c,d(c))$ is a univalent disc and $|c|<d(c)\le\beta(G)<\rho$.
\item By (b), $0\in\U$ and $d(0)\ge\sqrt3/4$.
\item $\U$ is open and $d$ is $1$-Lipschitz on $\U$, because $D(c',d(c)-|c-c'|)\subset D(c,d(c))$.
\end{itemize}

A point $w\in\partial D(c,d(c))$ is called a \emph{singular point} of $c$ if $h_c$ does not extend to a holomorphic function with values in $\D$ in any neighbourhood of $w$. Let $N(c)$ be the set of singular points of $c$.

\begin{lemma}\label{lem:Nc}
If $c\in\U$, then $N(c)$ is compact and not empty. For $w\in N(c)$ the limit $z_w=\lim_{t\to1^-}h_c(tw)$ exists, $G(z_w)=w$, and $|z_w|=1$ or $f(z_w)=0$.
\end{lemma}

\begin{proof}
Suppose that there is no singular point. By compactness there is a $\delta>0$ such that $h_c$ extends to $D(w,\delta)$ for every $w$ on the boundary circle. If two of these discs meet, then the midpoint of their centres belongs to both discs and to $D(c,d(c))$. So the extensions agree, and $h_c$ extends to a larger concentric disc, which contradicts the definition of $d(c)$. The points that are not singular form an open subset of the circle, so $N(c)$ is closed.

Let $w\in N(c)$. Since $0$ and $w$ lie in the closed disc, $[0,w)\subset D(c,d(c))$. The set of limit points of $h_c(tw)$ for $t\to1$ is connected, and $G=w$ on it. As $G$ is not constant and holomorphic near the closed disc, this set is finite. So it is one point $z_w$. If $|z_w|<1$ and $f(z_w)\ne0$, the local inverse of $G$ at $z_w$ would extend $h_c$ to a neighbourhood of $w$.
\end{proof}

\begin{lemma}\label{lem:empty}
If $c,c'\in\U$ and $w\in N(c')$, then $|w-c|\ge d(c)$.
\end{lemma}

\begin{proof}
If $|w-c|<d(c)$, then $h_c$ is defined near $w$ and agrees with $h_{c'}$ on the intersection of the two discs. So it extends $h_{c'}$ to a neighbourhood of $w$.
\end{proof}

\begin{lemma}\label{lem:K}
The function $\psi(c)=d(c)^2-|c|^2$ on $\U$ attains its maximum. The set $K$ of maximum points is convex and compact, and $0\in\conv N(c_0)$ for every $c_0\in K$.
\end{lemma}

\begin{proof}
\emph{Existence.} We have $\psi>0$. Let $\psi(c_n)\to S=\sup\psi\ge d(0)^2$ and $c_n\to c_*$. The numbers $d(c_n)-|c_n|=\psi(c_n)/(d(c_n)+|c_n|)$ are bounded below by a positive constant. So there is a $\delta>0$ with $D(c_*,|c_*|+\delta)\subset D(c_n,d(c_n))$ for large $n$. Hence $c_*\in\U$, and $\psi(c_*)=S$ by continuity. The same argument shows that $K$ is closed.

\emph{Convexity.} For $s>0$ let $D_{c,s}=\{w:|w|^2-2\Re(\bar wc)<s\}=D(c,\sqrt{|c|^2+s})$. If $c$ lies on the segment between $c_1,c_2\in K$, then $D_{c,S}\subset D_{c_1,S}\cup D_{c_2,S}$, because the defining expression is affine in $c$. Here $D_{c_i,S}=D(c_i,d(c_i))$. The functions $h_{c_1}$ and $h_{c_2}$ agree on the intersection of these two discs and give a holomorphic function on the union. So $c\in\U$ and $\psi(c)\ge S$.

\emph{Convex hull.} Suppose that $c_0\in K$ and $0\notin\conv N(c_0)$. Then there is a unit vector $\nu$ with $\Re(\bar w\nu)<0$ for all $w\in N(c_0)$. For small $\eps>0$ let $c_\eps=c_0+\eps\nu\in\U$ and choose $w_\eps\in N(c_\eps)$. By Lemma~\ref{lem:empty}, $|w_\eps-c_0|\ge d(c_0)$, so
\[
\psi(c_\eps)=|w_\eps|^2-2\Re(\bar w_\eps c_\eps)\ge\psi(c_0)-2\eps\Re(\bar w_\eps\nu).
\]
As $\psi(c_\eps)\le\psi(c_0)$, we get $\Re(\bar w_\eps\nu)\ge0$. Let $w_*$ be a limit point of $w_\eps$ for $\eps\to0$. Then $\Re(\bar w_*\nu)\ge0$, and $w_*\in N(c_0)$ by the following remark. This is a contradiction.

\emph{Remark $(*)$.} If $c_n\to c_0$ in $\U$, $w_n\in N(c_n)$ and $w_n\to w_*$, then $w_*\in N(c_0)$. Indeed $|w_*-c_0|=d(c_0)$. If $w_*\notin N(c_0)$, then $h_{c_0}$ extends to a small disc $V$ around $w_*$. For large $n$ we have $w_n\in V$ and $[0,w_n]\subset D(c_0,d(c_0))\cup V$. The extended function agrees with $h_{c_n}$ near $0$, hence along the segment, and extends $h_{c_n}$ to a neighbourhood of $w_n$. This contradicts $w_n\in N(c_n)$.
\end{proof}

\begin{lemma}\label{lem:twopoints}
Let $c_0$ be an extreme point of $K$ and suppose that $N(c_0)=\{w_1,w_2\}$. Then $z_{w_1}$ and $z_{w_2}$ are not both critical points of $G$ in $\D$.
\end{lemma}

\begin{proof}
Suppose that they are. By Lemma~\ref{lem:K}, $w_2=-\lambda w_1$ with $\lambda>0$. Let $\nu$ be a unit vector perpendicular to $w_1$ and let $c_t=c_0+t\nu$. Then $|w_j-c_t|^2-|c_t|^2=\psi(c_0)$ for $j=1,2$, and $\psi(c_t)\le\psi(c_0)$ by the choice of $c_0$. If equality holds for all small $|t|$, then $c_0$ is an interior point of a segment in $K$, which is impossible.

So there are $t_n\to0$ with $\psi(c_{t_n})<\psi(c_0)$. Choose $w^{(n)}\in N(c_{t_n})$. Then $|w^{(n)}-c_{t_n}|=d(c_{t_n})<|w_j-c_{t_n}|$, so $w^{(n)}\ne w_1,w_2$. By $(*)$ we may assume that $w^{(n)}\to w_1$. Let $z_1=z_{w_1}$. Choose a neighbourhood $V_1\subset\D$ of $z_1$ and $\eta>0$ such that $G:V_1\to D(w_1,\eta)$ is a proper map that is branched only over $w_1$. Choose $p\in[0,w_1)$ so close to $w_1$ that $p\in D(w_1,\eta)$ and $h_{c_0}(p)\in V_1$. For large $n$ we have $h_{c_{t_n}}(p)=h_{c_0}(p)$. The segment $[p,w^{(n)}]$ is contained in $D(w_1,\eta)$. It does not contain $w_1$, since $w_1$ lies outside the closed disc with centre $c_{t_n}$ and radius $d(c_{t_n})$. So $h_{c_{t_n}}$ can be continued along this segment inside $V_1$ and beyond $w^{(n)}$. This contradicts $w^{(n)}\in N(c_{t_n})$.
\end{proof}

From now on $c_0$ is an extreme point of $K$, and $R=d(c_0)<\rho$.

\section{Two types of singular points}\label{sec:types}

Let $R_1=692060/2^{20}\approx0.66$. Let $c\in\U$, $w\in N(c)$ and $\beta=\arg w$, and let $\gamma(t)=h_c(te^{i\beta})$ for $0\le t<|w|$. Then $G(\gamma(t))=te^{i\beta}$.
\begin{itemize}
\item \textbf{Type A:} $|\gamma(t)|<R_1$ for all $t$. By Lemma~\ref{lem:Nc} the end point $z=z_w$ satisfies $|z|\le R_1$, $f(z)=0$ and $G(z)=w$, and $|z|\ge1/\sqrt3$ by (a). We put $w'=w$ and $e=0$.
\item \textbf{Type B:} otherwise. Let $t^*$ be the smallest $t$ with $|\gamma(t)|=R_1$, and put $z'=\gamma(t^*)$, $w'=G(z')=t^*e^{i\beta}$ and $e=|w|-t^*>0$. Then $w=w'+e\,e^{i\beta}$. (From now on $e$ denotes this length, except in the factor $\frac e2$ of the estimates for Taylor coefficients.)
\end{itemize}
What the path does after the time $t^*$ is not used. So the two types cover all cases, including end points on the unit circle and paths that cross the circle $|z|=R_1$ several times.

\begin{lemma}\label{lem:cone}
For type B let $\eps=\beta-\arg z'$. Then $\Re(e^{-i\eps}f(z'))\ge0$.
\end{lemma}

\begin{proof}
At $t^*$ the derivative of $|\gamma|^2$ is not negative, so $\Re(\gamma'(t^*)\overline{z'})\ge0$. Insert $\gamma'(t^*)=e^{i\beta}/f(z')$ and multiply by $|f(z')|^2>0$. This gives $\Re(e^{-i\beta}z'f(z'))\ge0$.
\end{proof}

In both cases $w'\in[0,w]$, $|w'|\ge\sqrt3/4$ and $0\le e<2\rho$. For type A the second statement follows from Lemma~\ref{lem:empty} with $c=0$. For type B the functions $h_c$ and $h_0$ agree on the intersection of their discs, and $h_0$ maps $D(0,\sqrt3/4)$ into $D(0,1/\sqrt3)$ by (b). So $|\gamma(t)|<1/\sqrt3<R_1$ for $t<\sqrt3/4$, and $t^*\ge\sqrt3/4$. The last statement follows from $|w|\le|c|+d(c)<2\rho$.

\section{An estimate with Ahlfors' metric}

For $z\in\D$ with $f(z)\ne0$ let $d_G(z)$ be the supremum of the $r$ for which there is a holomorphic $h:D(G(z),r)\to\D$ with $G\circ h=\mathrm{id}$ and $h(G(z))=z$. If $f(z)=0$, put $d_G(z)=0$. Then $d_G\le\beta(G)<\rho$.

\begin{lemma}[Ahlfors \cite{Ahlfors}]\label{lem:ahlfors}
For $z\in\D$ we have $(1-|z|^2)|f(z)|\le\Omega(d_G(z))$, where $\Omega(d)=\dfrac{2\sqrt d\,(3\rho-d)}{\sqrt{3\rho}}$.
\end{lemma}

\begin{proof}
Let $A=\sqrt{3\rho}$ and $\sigma(d)=\dfrac{A}{2\sqrt d\,(A^2-d)}=\dfrac1{\Omega(d)}$. Since $\sqrt d\,(A^2-d)$ increases for $d<A^2/3=\rho$, the function $\sigma$ decreases on $(0,\rho)$. Let $0<r<1$ and
\[
u(z)=\sigma(d_G(z))\,|f(z)|\,\frac{r^2-|z|^2}r\qquad(|z|<r).
\]
The function $d_G$ is continuous where $f\ne0$. Near a zero $z_c$ of $f$ of order $k$ we have $d_G(z)=|G(z)-G(z_c)|$. So $u$ extends continuously to $z_c$, with a positive value if $k=1$ and the value $0$ if $k\ge2$. As $u\to0$ for $|z|\to r$, it has a maximum at some $z_0$, and we may assume $u(z_0)>0$. If $f(z_0)\ne0$, let $w_b$ be a singular point of the branch of the inverse at $z_0$ with $|w_b-G(z_0)|=d_G(z_0)$. If $f(z_0)=0$, let $w_b=G(z_0)$; in this case the zero is simple. In both cases $\zeta=\sqrt{G-w_b}$ is holomorphic near $z_0$ with $\zeta'\ne0$, and
\[
\lambda=\frac{A\,|\zeta'|}{A^2-|\zeta|^2}
\]
satisfies $\Delta\log\lambda=4\lambda^2$. Near $z_0$ we have $d_G(z)\le|G(z)-w_b|=|\zeta|^2<\rho$. As $\sigma$ decreases, $\sigma(d_G)|f|\ge\sigma(|\zeta|^2)|f|=\lambda$, with equality at $z_0$. So $\log\lambda+\log\frac{r^2-|z|^2}r$ has a local maximum at $z_0$, and
\[
0\ge4\lambda(z_0)^2-\frac{4r^2}{(r^2-|z_0|^2)^2}.
\]
This means $u(z_0)\le1$. Let $r\to1$.
\end{proof}

\begin{corollary}\label{cor:tangent}
For type B and every $e_0\in(0,\rho)$,
\[
|f(z')|\le t_0+t_1e,\qquad t_1=\frac{\Omega'(e_0)}{1-R_1^2},\quad t_0=\frac{\Omega(e_0)-\Omega'(e_0)e_0}{1-R_1^2}.
\]
\end{corollary}

\begin{proof}
If $d_G(z')>e$, then the branch at $z'$ would extend $h_c$ to a neighbourhood of $w$. So $d_G(z')\le\min(e,\rho)$. On $[0,\rho]$ the function $\Omega$ is increasing, it is concave on $(0,\infty)$, and $\Omega'(e_0)>0$. Hence $\Omega(d_G(z'))\le\Omega(\min(e,\rho))\le\Omega(e_0)+\Omega'(e_0)(e-e_0)$.
\end{proof}

We use the five values $e_0\in\{1/2560,\,1/512,\,1/128,\,1/32,\,1/10\}$ and write $t_0^{(k)},t_1^{(k)}$ $(k=0,\dots,4)$ for the corresponding numbers.

\section{The certificate inequality}\label{sec:cert}

Let $D_{-1}f=G$, $D_0f=f$, $D_1f=f'$ and $D_2f=f''$. Then $D_df(p)=D_d1(p)+\sum_{k\ge2}a_k\ell_{d,k}(p)$ with $D_{-1}1(p)=p$, $D_01=1$, $D_11=D_21=0$ and
\[
\ell_{-1,k}(p)=\frac{p^{k+1}}{k+1},\quad\ell_{0,k}(p)=p^k,\quad\ell_{1,k}(p)=kp^{k-1},\quad\ell_{2,k}(p)=k(k-1)p^{k-2}.
\]
Put $A_2=1$ and $A_k=B_k$ for $k\ge3$. In this section and in the description of the certificates $K$ is a natural number, not the set $K$ of Section~\ref{sec:sing}.

\begin{lemma}\label{lem:cert}
Let finitely many $(d_t,p_t,c_t)$ and $(\zeta_i,\gamma_i,\kappa_i)$ be given with $|p_t|,|\zeta_i|<1$, $c_t\in\C$ and $\kappa_i\ge0$. Let
\[
E_k=\sum_tc_t\,\ell_{d_t,k}(p_t)+\sum_i\kappa_i(1-|\zeta_i|^2)e^{-i\gamma_i}\zeta_i^k .
\]
Then for all $G\in\B$ and all $K\ge2$
\[
\Re\sum_tc_tD_{d_t}f(p_t)+\sum_i\kappa_i\Bigl[(1-|\zeta_i|^2)\Re(e^{-i\gamma_i}f(\zeta_i))-1\Bigr]\ \ge\ C_0-\sum_{k=2}^KA_k|E_k|-T,
\]
where $C_0$ is the value of the left-hand side for $f=1$ and $T$ is any upper bound for $\sum_{k>K}\frac e2(k+2)|E_k|$. The terms in square brackets are not positive.
\end{lemma}

\begin{proof}
The left-hand side equals $C_0+\Re\sum_{k\ge2}a_kE_k$. Apply Lemma~\ref{lem:coeff}.
\end{proof}

The programs use the following bound. Let $n=K+1$ and, for $0<q<1$,
\begin{align*}
\tau_0(q)&=q^n\Bigl(\frac{n+2}{1-q}+\frac q{(1-q)^2}\Bigr), &
\tau_{-1}(q)&=\frac{n+2}{n+1}\cdot\frac{q^{n+1}}{1-q},\\
\tau_1(q)&=\frac{n(n+2)q^{n-1}}{1-r}, &
\tau_2(q)&=\frac{n(n-1)(n+2)q^{n-2}}{1-r'},
\end{align*}
where
\[
r=q\,\frac{(n+1)(n+3)}{n(n+2)}<1\qquad\text{and}\qquad r'=q\,\frac{(n+1)(n+3)}{(n-1)(n+2)}<1
\]
are required. Then $\sum_{k\ge n}(k+2)|\ell_{d,k}(p)|\le\tau_d(|p|)$. For $d=0$ this is an identity. For $d=-1$ it holds because $(k+2)/(k+1)$ decreases. For $d=1,2$ the quotient of consecutive terms decreases, so the sum is at most that of a geometric series. Hence
\[
T=\frac e2\Bigl(\sum_t|c_t|\,\tau_{d_t}(|p_t|)+\sum_i\kappa_i(1-|\zeta_i|^2)\,\tau_0(|\zeta_i|)\Bigr)
\]
is admissible in Lemma~\ref{lem:cert}.

The inequality of Lemma~\ref{lem:cert} holds for all multipliers $c_t$ and all $\kappa_i\ge0$. They can be found by floating-point linear programming, and only the right-hand side has to be computed rigorously. A stored set of multipliers is called a \emph{certificate}. The number $K$ is $44$, $60$, $90$ or $120$, depending on the certificate.

\section{Preliminary constants}\label{sec:const}

For $s\le R_1$ let $P(s)$ and $Q(s)$ be the suprema of $|\Re(e^{i\theta}f'(z))|$ and $|\Im(e^{i\theta}f'(z))|$ over all $G\in\B$ and all $z=se^{i\theta}$ with $f(z)=0$. Let $F(s)$ be the supremum of $|f''(z)|$ over all $G\in\B$ and all $|z|\le s$, and let $F_1$ be the supremum of $|f'(z)|$ over all $G\in\B$ and all $|z|\le R_1$. By the maximum principle it is enough to bound these functions for $|z|=s$ and $|z|=R_1$.

\begin{lemma}\label{lem:scale}
The functions $sP(s)$ and $sQ(s)$ do not decrease. The supremum of $|\arg(G(z)/z)|$ over all $G\in\B$ and all $z$ with $f(z)=0$ and $|z|=s$ does not decrease in $s$.
\end{lemma}

\begin{proof}
Let $f(s)=0$, $s<s'$ and $\lambda=s/s'$. The function $G_\lambda(z)=G(\lambda z)/\lambda$ belongs to $\B$, since $(1-|z|^2)|f(\lambda z)|\le(1-|z|^2)/(1-\lambda^2|z|^2)\le1$. Its derivative $f_\lambda(z)=f(\lambda z)$ satisfies $f_\lambda(s')=0$ and $s'f_\lambda'(s')=sf'(s)$. Moreover $G_\lambda(s')/s'=G(s)/s$.
\end{proof}

The file \texttt{constants.json} contains $43$ grid points $s_1<\dots<s_{43}=R_1$, starting with $s_1\approx0.57798$, upper bounds $\Ph(s_k)\ge P(s_k)$, $\Qh(s_k)\ge Q(s_k)$ and $\Fh(s_k)\ge F(s_k)$, and $\Fh_1=9.239\ge F_1$. For example, $\Ph(R_1)=8.3595$, $\Qh(R_1)=3.0608$ and $\Fh(R_1)=69.792$. Each value is proved by certificates as in Lemma~\ref{lem:cert}; the condition $f(z)=0$ enters with a complex multiplier. The bounds for $F$ and $F_1$ come from $16$ directions and are divided by $\cos(\pi/16)$. If $s_a\le s\le s_b\le R_1$ and $s_k$ is the first grid point with $s_k\ge s_b$, then Lemma~\ref{lem:scale} gives
\[
P(s)\le\frac{s_k}{s_a}\Ph(s_k),\qquad Q(s)\le\frac{s_k}{s_a}\Qh(s_k),\qquad F(s)\le\Fh(s_k).
\]

\begin{lemma}\label{lem:nonzero}
Let $z=R_1e^{i\theta}$. Then
\[
|\Re(e^{i\theta}f'(z))|\le\Ph(R_1)+\nu_P|f(z)|,\qquad|\Im(e^{i\theta}f'(z))|\le\Qh(R_1)+\nu_Q|f(z)|
\]
with $\nu_P=2.0839$ and $\nu_Q=7.0651$.
\end{lemma}

\begin{proof}
Without the condition $f(z)=0$, a certificate with the multiplier $\nu$ for this condition gives $\Re(\text{direction}\cdot f'(z))\le M+|\nu||f(z)|$. For $-\Re$ and for $\Im$ this is the claim; the other sign of $\Im$ follows by complex conjugation. The certificate for $+\Re$ has $M\le-2.085$ and $|\nu|\le9.61$. Let $\eta^*=(\Fh_1-\Ph(R_1))/\nu_P$. If $|f(z)|\le\eta^*$, then $M+|\nu|\eta^*\le\Ph(R_1)$. If $|f(z)|\ge\eta^*$, then $|f'(z)|\le\Fh_1=\Ph(R_1)+\nu_P\eta^*\le\Ph(R_1)+\nu_P|f(z)|$.
\end{proof}

\begin{lemma}\label{lem:angles}
The following statements hold.
\begin{enumerate}
\item If $f(z)=0$ and $|z|\le R_1$, then $|\arg(G(z)/z)|\le5.5^\circ$.
\item If $|z|=R_1$, then $\Re(G(z)/z)>0$.
\item For type B, $|\eps|<E_0:=\langle15360\rangle\approx21.09^\circ$.
\end{enumerate}
\end{lemma}

\begin{proof}
Certificates prove 1 for $|z|=R_1$ and 2. Lemma~\ref{lem:scale} extends 1 to smaller $|z|$. For 3 note that $\eps=\arg(G(z')/z')$. By 2 we have $|\eps|<90^\circ$, and by complex conjugation we may assume $\eps\ge0$. Divide $[E_0,90^\circ]$ into the seven intervals with the end points
\[
\langle15360\rangle,\ \langle16500\rangle,\ \langle18500\rangle,\ \langle21500\rangle,\ \langle26000\rangle,\ \langle32768\rangle,\ \langle43700\rangle,\ \langle65536\rangle.
\]
If $\eps\in[\eps_a,\eps_b]$, then $\arg(G(z')/z')\in[\eps_a,\eps_b]$, and $\arg f(z')\in[\eps_a-90^\circ,\eps_b+90^\circ]$ by Lemma~\ref{lem:cone}. Divide the second range in the middle. This gives two cones of opening less than $180^\circ$, and all conditions become linear. In each of the $14$ cases a certificate gives a contradiction.
\end{proof}

\begin{lemma}\label{lem:closezeros}
If $z_2\ne z_3$ are zeros of $f$ with $|z_2|,|z_3|\le R_1$, then their arguments differ by more than $\delta_0:=\langle3640\rangle\approx4.9988^\circ$. If $f(z)=0$ and $z=se^{i\theta}$ with $s\le R_1$, then $\Re(e^{i\theta}f'(z))<0$.
\end{lemma}

\begin{proof}
Let $p(s)$ be the infimum of $-\Re(e^{i\theta}f'(z))$ over all $G\in\B$ and all zeros $z=se^{i\theta}$ of $f$. As in Lemma~\ref{lem:scale}, $p(s)\ge(s'/s)\,p(s')$ for $s<s'$. The certificates show $p(s_k)>0$ for every grid point, for instance $p(R_1)\ge2.085$. Therefore $p(s)\ge p(s_k)$ for $s\le s_k$; here $p(s_k)\ge0$ is used. This proves the second statement.

Let $|z_2|\le|z_3|$ and $\delta=z_3-z_2$. From $0=f(z_3)=\delta f'(z_2)+\delta^2\int_0^1(1-t)f''(z_2+t\delta)\,dt$ we get $|\delta|\ge2|f'(z_2)|/F(R_1)$. Let $s_0=605028/2^{20}<1/\sqrt3$. By (a), $|z_2|\in(s_{k-1},s_k]$ for some $k$. If the arguments differ by at most $\delta_0$, then
\[
|\delta|^2\le(R_1-s_{k-1})^2+4R_1^2\sin^2(\delta_0/2).
\]
For all $43$ values of $k$ the programs verify that $2p(s_k)/\Fh(R_1)$ is larger than the square root of the right-hand side. For the last interval this is $0.0597>0.0576$.
\end{proof}

\begin{lemma}[computation]\label{lem:AA}
If $z_2\ne z_3$ are zeros of $f$ with $|z_2|,|z_3|\le R_1$, then their arguments differ by more than $\delta_L:=\langle29130\rangle\approx40.004^\circ$. In particular they differ by more than $\delta_A:=\langle29127\rangle\approx39.9998^\circ$.
\end{lemma}

\begin{proof}
A difference of at most $\delta_0$ is excluded by Lemma~\ref{lem:closezeros}. For differences in $[\delta_0,\delta_L]$ let $|z_2|\le|z_3|$ and $\arg z_2=0$. After a reflection we have $\arg z_3\in[\delta_0,\delta_L]$. Divide the set of the possible $(|z_2|,|z_3|,\arg z_3)$ into boxes. We call the first boxes \emph{root boxes} and the boxes that are not divided further \emph{leaves}. For each leaf a contradiction follows from the linear inequalities for $f$ in Lemmas~\ref{lem:boxA} and~\ref{lem:fine} below. There are $16$ root boxes and $205$ leaves.
\end{proof}

\section{Linear inequalities on boxes}\label{sec:boxes}

A box for an angle has a centre $\theta^0$ and a half-width $h$ in radians. If the end points of an interval for an angle are integers with an odd sum, the integer below the midpoint is used as the centre and $h$ is the larger of the two distances. This rule is not used for radii: for an interval $[s_a,s_b]$ of radii we always take $s^0=\frac12(s_a+s_b)$ and $h_r=\frac12(s_b-s_a)$. The point $z^0$ is the centre of the box.

\begin{lemma}[boxes for type A]\label{lem:boxA}
Let $f(z)=0$, $z=se^{i\theta}$, $|s-s^0|\le h_r$, $|\theta-\theta^0|\le h$ and $z^0=s^0e^{i\theta^0}$. Put $X=h_r+s^0h^2/2$, $Y=s^0h$ and $\Delta^2=X^2+Y^2$. If $P$, $Q$ and $F$ are upper bounds on the box, then
\begin{gather*}
|\Re f(z^0)|\le XP+YQ+\tfrac12\Delta^2F,\qquad|\Im f(z^0)|\le YP+XQ+\tfrac12\Delta^2F,\\
|G(z^0)-G(z)|\le\tfrac12\Delta^2\bigl(\sqrt{P^2+Q^2}+\tfrac13\Delta F\bigr).
\end{gather*}
\end{lemma}

\begin{proof}
Let $\delta=z-z^0$. Then $\delta e^{-i\theta}=s-s^0e^{i(\theta^0-\theta)}=x+iy$ with $|x|\le X$ and $|y|\le Y$. We have $f(z^0)=-\delta f'(z)+\delta^2\int_0^1(1-t)f''(z-t\delta)\,dt$. Write $f'(z)=-e^{-i\theta}(p+iq)$ with $|p|\le P$ and $|q|\le Q$. Then $-\delta f'(z)=(x+iy)(p+iq)$. As $f(z)=0$, we have $G(z^0)-G(z)=\delta^2\int_0^1(1-t)f'(z-t\delta)\,dt$ with $|f'(z-t\delta)|\le|f'(z)|+t|\delta|F$.
\end{proof}

\begin{lemma}[boxes for type B]\label{lem:boxB}
Let $|\arg z'-\theta^0|\le h$, let $\eps\in[\eps_a,\eps_b]$ with centre $\eps_m$ and half-width $\Delta\eps\le90^\circ$, and let $z^0=R_1e^{i\theta^0}$. Put
\[
r_1=hR_1\Fh_1,\qquad r_g=h\Bigl(\frac1{1-R_1^2}+\frac{\artanh R_1}{R_1}\Bigr).
\]
Then for all $k$:
\begin{enumerate}
\item $-\Re(e^{-i\eps_m}f(z^0))\le r_1+\sin(\Delta\eps)\,(t_0^{(k)}+t_1^{(k)}e)$;
\item $\Re(e^{-i\phi}f(z^0))\le t_0^{(k)}+t_1^{(k)}e+r_1$ for all $\phi$;
\item $\Re(ie^{-i(\eps_a+\theta^0)}G(z^0))/R_1\le r_g$ and $\Re(-ie^{-i(\eps_b+\theta^0)}G(z^0))/R_1\le r_g$;
\item $|G(z')-G(z^0)|\le hR_1(t_0^{(k)}+t_1^{(k)}e)+\frac12h^2R_1^2\Fh_1$;
\item $|w-G(z^0)-e\,e^{i(\eps_m+\theta^0)}|$ is at most the right-hand side of 4 plus $(h+\Delta\eps)e$.
\end{enumerate}
\end{lemma}

\begin{proof}
Along the arc from $z'$ to $z^0$ we have $|f(z')-f(z^0)|\le r_1$. With Corollary~\ref{cor:tangent} this gives 2. If $\eps=\eps_m+\eta$, then Lemma~\ref{lem:cone} gives
\[
\Re(e^{-i\eps_m}f(z'))=\cos\eta\,\Re(e^{-i\eps}f(z'))-\sin\eta\,\Im(e^{-i\eps}f(z'))\ge-\sin(\Delta\eps)|f(z')|,
\]
and 1 follows. For 3 use $\eps=\arg(G(z')/z')$ and the bound $\bigl(\frac1{1-R_1^2}+\frac{\artanh R_1}{R_1}\bigr)/R_1$ for the derivative of $G(z)/z$ on $|z|=R_1$. For 4 integrate $|f|\le|f(z')|+tR_1\Fh_1$ along the arc. For 5 use $|e^{i\beta}-e^{i(\eps_m+\theta^0)}|\le h+\Delta\eps$.
\end{proof}

\begin{lemma}[refined inequalities]\label{lem:fine}
Keep the notation of Lemmas~\ref{lem:boxA} and~\ref{lem:boxB}.

\noindent\emph{Type A.} Let the box be $[s_a,s_b]\times[\theta_a,\theta_b]$ with $\theta_b-\theta_a\le180^\circ$. Put $\Delta_1^2=(s_b-s_a+\frac12s_bh^2)^2+(s_bh)^2$, $X_3=h_r+2s^0h^2$ and $\Delta_3^2=X_3^2+(2s^0h)^2$. Then
\begin{enumerate}
\item $\Re f(s_be^{i\theta^0})\le\frac12s_bh^2P+s_bhQ+\frac12\Delta_1^2F$ and $-\Re f(s_ae^{i\theta^0})\le s_ahQ+\frac12\Delta_1^2F$;
\item $\Im f(s^0e^{i\theta_b})\le X_3Q+\frac12\Delta_3^2F$ and $-\Im f(s^0e^{i\theta_a})\le X_3Q+\frac12\Delta_3^2F$.
\end{enumerate}
\emph{Type B.} Let $[\theta_a,\theta_b]$ be the interval for $\arg z'$ with $(\theta_b-\theta_a)+(\eps_b-\eps_a)\le180^\circ$, and put $\eta_k=t_0^{(k)}+t_1^{(k)}e$. Then for all $k$
\begin{enumerate}[resume]
\item $\Re(ie^{-i(\theta_a+\eps_a)}G(z^0))$ and $\Re(-ie^{-i(\theta_b+\eps_b)}G(z^0))$ are at most $hR_1\eta_k+\frac12h^2R_1^2\Fh_1$;
\item $-\Re(e^{-i\eps_m}f(z^0))\le\sin(\Delta\eps)\eta_k+q^*(\Qh+\nu_Q\eta_k)+p^*(\Ph+\nu_P\eta_k)+\frac12h^2R_1^2\Fh(R_1)$, where $\Ph,\Qh$ are the values at $R_1$ and
\[
q^*=|\cos\eps_m|R_1h+\tfrac12|\sin\eps_m|R_1h^2,\qquad p^*=|\sin\eps_m|R_1h+\tfrac12|\cos\eps_m|R_1h^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
1 and 2: At the zero $z=se^{i\theta}$ let $e^{i\theta}f'(z)=p+iq$. Then $-P\le p<0$ by Lemma~\ref{lem:closezeros}, and $|q|\le Q$. For a point $\zeta$ write $e^{-i\theta}(\zeta-z)=x+iy$. Then $f(\zeta)=(x+iy)(p+iq)+\rho_2$ with $|\rho_2|\le\frac12|\zeta-z|^2F$. If $\zeta=s_be^{i\theta^0}$, then $x\ge-\frac12s_bh^2$, so $xp\le\frac12s_bh^2P$, and $|y|\le s_bh$. If $\zeta=s_ae^{i\theta^0}$, then $x\le0$, so $xp\ge0$. If $\zeta=s^0e^{i\theta_b}$, then $y=s^0\sin(\theta_b-\theta)\ge0$, so $yp\le0$. If $\zeta=s^0e^{i\theta_a}$, then $y\le0$, so $yp\ge0$. Insert this into the real part $xp-yq$ and the imaginary part $xq+yp$.

3: We have $\arg w'\in[\theta_a+\eps_a,\theta_b+\eps_b]$, and the length of this interval is at most $180^\circ$. So $\Im(e^{-i(\theta_a+\eps_a)}w')\ge0\ge\Im(e^{-i(\theta_b+\eps_b)}w')$. Combine this with 4 of Lemma~\ref{lem:boxB}.

4: We have $f(z^0)=f(z')+(z^0-z')f'(z')+\rho_2$ and $e^{-i\arg z'}(z^0-z')=R_1(\cos\varphi-1+i\sin\varphi)$ with $|\varphi|\le h$. Write $e^{i\arg z'}f'(z')=p+iq$. By Lemma~\ref{lem:nonzero}, $|p|\le\Ph+\nu_P|f(z')|$ and $|q|\le\Qh+\nu_Q|f(z')|$. The real and imaginary parts of $(z^0-z')f'(z')$ are at most $R_1h|q|+\frac12R_1h^2|p|$ and $R_1h|p|+\frac12R_1h^2|q|$ in absolute value. Use this in the proof of 1 of Lemma~\ref{lem:boxB}.
\end{proof}

A condition $|w-c|\le r$ is the same as $\Re(e^{-i\phi}(w-c))\le r$ for all $\phi$. We use it for finitely many $\phi$. So every box gives a system of inequalities that are linear in $G$, in $c_0$, in the numbers $e$ and in $R$.

\paragraph{How a contradiction is checked.} Multiply these inequalities, and inequalities of the form $(1-|\zeta|^2)\Re(e^{-i\gamma}f(\zeta))\le1$, by nonnegative multipliers and add them. The result has the form $0\ge T_G+T_c+T_e-\Lambda R+\text{const}$. Here $T_G$ is linear in $G$ and is bounded below by Lemma~\ref{lem:cert}. The term $T_c$ is linear in $c_0$ and is bounded below with $|c_0|<\rho$. The term $T_e$ is linear in the numbers $e$ and is bounded below with $0\le e<2\rho$. Finally $\Lambda\ge0$ and $R<\rho$. If the lower bound for the right-hand side is positive, no $G$ belongs to the box.

\section{Division into cases}\label{sec:cases}

For a singular point of type A let the \emph{nominal angle} be $\alpha=\arg z$, and for type B let $\alpha=\beta=\arg w$. By Lemma~\ref{lem:angles}, $|\alpha-\beta|\le5.5^\circ$ for type A. The following thresholds are used.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$\delta_0=\langle3640\rangle$ & $\delta_1=\langle139083\rangle$ & $\alpha_{AB}=\langle119400\rangle$ & $\alpha_{BB}=\langle129000\rangle$\\
$4.9988^\circ$ & $191.0014^\circ$ & $163.97^\circ$ & $177.15^\circ$\\ \bottomrule
\end{tabular}
\end{center}
The distance $\angle(\cdot,\cdot)$ between two angles is measured in $[0^\circ,180^\circ]$. The \emph{gaps} of three angles are the three angles between cyclic neighbours. Their sum is $360^\circ$.

\begin{lemma}\label{lem:cases}
At least one of the following holds.
\begin{itemize}
\item \textbf{Case I-AB:} $N(c_0)$ contains a point of type A and a point of type B whose nominal angles have a distance in $[\alpha_{AB},180^\circ]$.
\item \textbf{Case I-BB:} $N(c_0)$ contains two points of type B whose nominal angles have a distance in $[\alpha_{BB},180^\circ]$.
\item \textbf{Case II:} $N(c_0)$ contains three points whose nominal angles have gaps in the following ranges: $[\delta_A,\delta_1]$ between two points of type A, $[\delta_0,\alpha_{AB}]$ between type A and type B, and $[\delta_0,\alpha_{BB}]$ between two points of type B.
\end{itemize}
\end{lemma}

\begin{proof}
\emph{Two points.} Since $0\notin N(c_0)$, the set $N(c_0)$ has at least two points by Lemma~\ref{lem:K}. If it has only two points, then $0$ lies between them by Lemma~\ref{lem:K}, and the distance of the angles $\beta$ is $180^\circ$. By Lemma~\ref{lem:twopoints} at least one of the points has type B. If one has type A, the distance of the nominal angles is at least $174.5^\circ$, and we have Case I-AB. Otherwise we have Case I-BB.

\emph{Three or more points.} By Carath\'eodory's theorem there are three different points $w_1,w_2,w_3$ in $N(c_0)$ with $0\in\conv\{w_1,w_2,w_3\}$. (If $0$ lies on a segment between two of them, the third one is arbitrary.) So the three gaps of the angles $\beta_j$ are at most $180^\circ$.

(i) All gaps of the nominal angles are at most $191^\circ$. Otherwise the three $\alpha_j$ lie on an arc of length less than $169^\circ$, and the three $\beta_j$ on an arc of length less than $180^\circ$. Then $0$ is not in the convex hull.

(ii) Suppose that a gap between a point of type A and a point of type B is at least $\alpha_{AB}$. By (i) the distance of the two angles is at least $\min(\alpha_{AB},169^\circ)=\alpha_{AB}$, and we have Case I-AB.

(iii) Consider a gap between two points of type B. If all three points have type B, then $\alpha_j=\beta_j$ and the gap is at most $180^\circ$. Now let point $1$ have type A and points $2$ and $3$ type B. The short arc between $\alpha_1$ and $\beta_1$ has length at most $5.5^\circ$. If it contains neither $\beta_2$ nor $\beta_3$, then the gap between points $2$ and $3$ is the same for the nominal angles as for the $\beta_j$, so it is at most $180^\circ$. Otherwise the arc contains exactly one of them, say $\beta_3$, because the three $\beta_j$ do not lie on an arc of length $5.5^\circ$. Let $x=\angle(\beta_1,\beta_3)$ and $y=\angle(\alpha_1,\beta_3)$, so that $x+y\le5.5^\circ$. The gap of the $\beta_j$ between points $1$ and $2$ is at most $180^\circ$. So the gap between points $2$ and $3$ is between $180^\circ-x$ and $180^\circ$. The angle $\alpha_1$ lies in this gap at distance $y$ from $\beta_3$. Therefore
\[
\angle(\alpha_1,\alpha_2)\ge180^\circ-x-y\ge174.5^\circ>\alpha_{AB},
\]
and we have Case I-AB. In all other situations a gap between two points of type B is at most $180^\circ$. If it is at least $\alpha_{BB}$, we have Case I-BB.

(iv) If neither Case I-AB nor Case I-BB holds, then gaps between type A and type B are less than $\alpha_{AB}$, and gaps between two points of type B are less than $\alpha_{BB}$. Gaps between two points of type A are at most $191^\circ<\delta_1$ by (i), and larger than $\delta_A$ by Lemma~\ref{lem:AA}. The lower bounds for the other gaps follow by subtracting the upper bounds of the remaining two gaps from $360^\circ=\langle262144\rangle$:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
types & gap & lower bound \\ \midrule
AAB & A--B & $262144-139083-119400=3661$\\
ABB & A--B & $262144-119400-129000=13744$\\
ABB & B--B & $262144-2\cdot119400=23344$\\
BBB & B--B & $262144-2\cdot129000=4144$\\ \bottomrule
\end{tabular}
\end{center}
All of these numbers are larger than $3640$. This is Case II.
\end{proof}

The rotations $G\mapsto e^{-i\tau}G(e^{i\tau}z)$ and the reflection $G\mapsto\overline{G(\bar z)}$ preserve $\B$, $\beta(G)$, the types and the property that $c_0$ is an extreme point of $K$. So we may put the first point at angle $0$ and choose an orientation.

\section{Case II}\label{sec:casetwo}

Here $|w_j-c_0|=R<\rho$ for $j=1,2,3$. The types are AAA, AAB, ABB or BBB. We use the following normalization, which can always be achieved.
\begin{itemize}
\item AAA: number the points such that $|z_1|\le|z_2|\le|z_3|$. If this order is clockwise, reflect.
\item AAB: number the points of type A such that $|z_1|\le|z_2|$. If the order $1,2,3$ is clockwise, reflect.
\item ABB: the point of type A has number $1$ and nominal angle $\alpha_1=0$, and $1,2,3$ is counterclockwise. A reflection replaces $(\alpha_2,\alpha_3)$ by $(360^\circ-\alpha_3,360^\circ-\alpha_2)$. So we may assume $\alpha_2+\alpha_3\le360^\circ$.
\item BBB: number the points counterclockwise such that the gap between $1$ and $2$ is the largest one.
\end{itemize}
Finally rotate such that $\arg z_1=0$ for type A and $\arg z_1'=0$ for type B.

A point of type A has the parameters $(|z|,\arg z)$ with $605028/2^{20}\le|z|\le R_1$. A point of type B has the parameters $(\arg z',\eps)$ with $|\eps|\le E_0$. Let $\dom$ be the set of all parameters that satisfy these conditions, the conditions of Case II and the normalization. In suitable units it is a convex polytope that is given by linear inequalities with integer coefficients. In the space of the free parameters its interior is not empty, so $\dom$ is the closure of $\interior\dom$.

The set $\dom$ is covered by finitely many root boxes, which are listed in Appendix~\ref{app:format}. Boxes are divided into halves at integer midpoints. In some of the files every box is first reduced to a smaller box by necessary conditions for $\dom$ (Appendix~\ref{app:reduce}); this does not remove any point of $\dom$. For every leaf one of the following is verified:
\begin{enumerate}[label=(\roman*)]
\item the box contains no point of $\interior\dom$ (a comparison of integers), or
\item the multipliers stored for the leaf give a contradiction as in Section~\ref{sec:boxes}.
\end{enumerate}
Every point of $\interior\dom$ lies in a leaf of kind (ii). There are only finitely many leaves, and they are closed. So the leaves of kind (ii) cover the closure of $\interior\dom$, which is $\dom$. In particular they cover the points on the boundary of $\dom$, for example those with $|z_1|=|z_2|$ or with two equal largest gaps. The contradiction holds for all points of the closed box.

\begin{proposition}[computation]\label{prop:two}
Case II is impossible. ($392$ root boxes, $36\,544$ leaves of kind (ii).)
\end{proposition}

\section{Case I}\label{sec:caseone}

Now only two points $w_1,w_2\in N(c_0)$ are used. In Case I-AB the first one has type A. We put the position angle of the first point ($\arg z_1$ or $\arg z_1'$) to $0$. By a reflection we may assume $\alpha_2-\alpha_1\in[\alpha_{AB},180^\circ]$ or $[\alpha_{BB},180^\circ]$. The parameters of the pair are divided into boxes as in Section~\ref{sec:casetwo}, and the same argument shows that the boundary of the parameter set is covered. This is needed: if $N(c_0)$ consists of two points of type B, the distance of their nominal angles is exactly $180^\circ$. For a box of pairs, one of the following is done.
\begin{enumerate}[label=(\roman*)]
\item The conditions $|w_j-c_0|\le R<\rho$ $(j=1,2)$ give a contradiction.
\item A constant $v\in\C$ is chosen, and we put
\[
c(G)=\tfrac12(w_1'+w_2')+v .
\]
\end{enumerate}

\begin{lemma}\label{lem:second}
If $|c(G)|<\sqrt3/8$, then $c(G)\in\U$, and there is a $u\in N(c(G))$ with $|u-c(G)|<\rho$.
\end{lemma}

\begin{proof}
Let $c=c(G)$. As $2|c|<\sqrt3/4\le d(0)$, there is an $\eta>0$ with $D(c,|c|+\eta)\subset D(0,d(0))$, so $c\in\U$. By Lemma~\ref{lem:Nc} there is a $u\in N(c)$, and $|u-c|=d(c)\le\beta(G)<\rho$.
\end{proof}

The condition $|c(G)|<\sqrt3/8$ is verified for the whole box as follows. We have $|w_j'|\ge\sqrt3/4$. The points $w_1',w_2'$ lie in the closed disc with centre $c_0$ and radius $R$, so $|w_1'-w_2'|<2\rho$. The angle between them is larger than $90^\circ$. So the law of cosines gives an upper bound for $|w_j'|$, and each $w_j'$ lies in a box in polar coordinates. (For a point of type A the interval of the angles is enlarged by $5.5^\circ$ on both sides, by Lemma~\ref{lem:angles}.) Each of these boxes is contained in a quadrilateral. As $|\frac12(x+y)+v|$ is a convex function of $(x,y)$, it is enough to check the $16$ pairs of corners.

Section~\ref{sec:types} applies to $c=c(G)$ and $w=u$. So $u$ has type A or B with a point $z_4$ (this is $z$ or $z'$), and with $w_4=u$ we have $|w_4-c(G)|=R_4<\rho$. The point $z_4$ ranges over the whole annulus $605028/2^{20}\le|z|\le R_1$ for type A, and over the whole circle $|z'|=R_1$ and all $|\eps|\le E_0$ for type B. For every box of positions of $z_4$ a contradiction is derived from $|w_4-c(G)|\le R_4<\rho$ and $|w_j-c_0|\le\rho$ $(j=1,2)$. The constant $v$ depends only on the box of the pair and not on $z_4$.

\paragraph{The case $u=w_1$.} In Case I-AB the first point has type A and $\arg z_1=0$. If $u$ has type A and $|\arg z_4|\le\delta_L$, then $z_4=z_1$ by Lemma~\ref{lem:AA}, so $u=w_1$ and $u-c(G)=\frac12(w_1-w_2')-v$. For such a box of pairs a separate certificate shows that $|\frac12(w_1-w_2')-v|\le R_4<\rho$ is contradictory. After that, boxes for $z_4$ of type A with $|\arg z_4|\le\delta_L$ need not be considered. No other coincidence needs special treatment, because the inequalities for a box of $z_4$ do not use that $z_4$ differs from $z_1$ and $z_2$.

\begin{lemma}\label{lem:direction}
Let $u$ be the point of Lemma~\ref{lem:second}, and let $\alpha_4$ be its nominal angle.
\begin{enumerate}
\item The distance between $\arg(u-c_0)$ and $\alpha_4$ is at most $W:=\langle22528\rangle=30.9375^\circ$.
\item Let $\arg(u-c_0)\in[\varphi_a,\varphi_b]$ with $\varphi_b-\varphi_a\le180^\circ$, let $\varphi_0$ be in this interval, and let $\Delta\varphi=\max(\varphi_b-\varphi_0,\varphi_0-\varphi_a)\le90^\circ$. Then
\begin{gather*}
\Im(e^{-i\varphi_a}(u-c_0))\ge0,\qquad\Im(e^{-i\varphi_b}(u-c_0))\le0,\\
\Re(e^{-i\varphi_0}(u-c_0))\ge\cos(\Delta\varphi)\,\Re(e^{-i\varphi_0}(w_j-c_0))\qquad(j=1,2).
\end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
1: By the choice of $c_0$, $|c_0|^2=R^2-\psi(c_0)\le R^2-\psi(0)<\rho^2-\frac3{16}$. By Lemma~\ref{lem:empty}, $|u|\ge d(0)\ge\sqrt3/4$. So the angle between $u-c_0$ and $u$ is at most $\arcsin\bigl(\sqrt{\rho^2-3/16}\,/\,(\sqrt3/4)\bigr)<25.4^\circ$. The distance between $\arg u$ and $\alpha_4$ is at most $5.5^\circ$ by Lemma~\ref{lem:angles}.

2: Only the last inequality needs a proof. By Lemma~\ref{lem:empty}, $|u-c_0|\ge d(c_0)=R=|w_j-c_0|$. So $\Re(e^{-i\varphi_0}(u-c_0))\ge|u-c_0|\cos\Delta\varphi\ge R\cos\Delta\varphi$.
\end{proof}

The inequalities in 2 are linear in $G$, $c_0$ and $e$, so they can be used as in Section~\ref{sec:boxes}. For the boxes of $z_4$ that need it, the interval from 1 is divided into finitely many cells, and a contradiction is derived for every cell. Without these inequalities, positions of $u$ inside $D(c_0,R)$ close to $w_2$ could not be excluded.

\begin{proposition}[computation]\label{prop:one}
Case I is impossible. (I-AB: $48$ root boxes and $851\,422$ leaves. I-BB: $32$ root boxes and $482$ leaves.)
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:cases}, every $G\in\B$ with $\beta(G)<\rho$ belongs to Case I-AB, Case I-BB or Case II. This contradicts Propositions~\ref{prop:two} and~\ref{prop:one}. So $\beta(G)\ge\rho$ for all $G\in\B$, and $B\ge\rho=0.471$ by Lemma~\ref{lem:landau}.
\end{proof}

\section{The computation}\label{sec:comp}

The multipliers were found with a floating-point linear programming solver. How they were found does not matter for the proof. The certificate consists of the table of constants with $525$ certificates for its entries, of $16$ certificates for Lemma~\ref{lem:angles} (two for 1 and 2, and $14$ for 3), and of $488$ binary files with $888\,653$ leaves ($723$~MB). Three programs check it.
\begin{itemize}
\item \texttt{replay.py} and \texttt{replay1.py}: a Python program that uses the ball arithmetic of Arb~\cite{Arb} through \texttt{python-flint} with $100$ bits.
\item \texttt{ballcheck}: a C++ program (started with \texttt{run\_ballcheck.py}) with its own ball arithmetic in double precision. Every operation adds an upper bound for its rounding error to the radius. The errors of $\pi$, $e$, square roots, $\artanh$ and the trigonometric functions and the tails of the series are included. A separate AI session (see Section~\ref{sec:ai}) wrote this program before it had seen the other two programs. It used the text of the proof, a description of the file format and a short program that reads the files but contains no inequalities.
\item \texttt{verify2.c}: a C program in quadruple precision that requires a margin of $10^{-12}$ for every leaf.
\end{itemize}
The first two programs are rigorous, and each of them is sufficient for the proof. As usual, this assumes that the compiler or interpreter, the libraries and the hardware work correctly. In \texttt{verify2.c} the rounding errors are only estimated: the quantities that are compared are proportional to the multipliers, the accumulated error is about $10^6\cdot2^{-113}\approx10^{-28}$ times the largest multiplier of a leaf, and according to \texttt{ballcheck} the lower bound in every leaf is at least $1.17\cdot10^{-9}$ times the largest multiplier of that leaf. The largest multiplier in the files is about $5\cdot10^{16}$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrl@{}}
\toprule
part & files & leaves & smallest margin \\ \midrule
table of constants, Lemmas \ref{lem:nonzero}--\ref{lem:closezeros} & -- & -- & $2.0\cdot10^{-4}$\\
Lemma \ref{lem:AA} & 16 & 205 & $2.1\cdot10^{-2}$\\
Case II, AAA & 81 & 7\,082 & $1.92\cdot10^{-6}$\\
Case II, AAB & 90 & 22\,666 & $1.79\cdot10^{-6}$\\
Case II, ABB & 100 & 3\,430 & $1.86\cdot10^{-6}$\\
Case II, BBB & 121 & 3\,366 & $1.92\cdot10^{-6}$\\
Case I-BB & 32 & 482 & $1.97\cdot10^{-6}$\\
Case I-AB & 48 & 851\,422 & $5.54\cdot10^{-8}$\\ \midrule
total & 488 & 888\,653 & \\ \bottomrule
\end{tabular}
\caption{The parts of the certificate. The margin is the smallest lower bound that \texttt{ballcheck} finds, after all rounding errors have been subtracted, rounded down. It depends on the size of the multipliers, so different parts cannot be compared. All three programs accept all parts.}
\label{tab:parts}
\end{table}

\paragraph{Tests.} The following tests are not part of the proof. They were done to find errors.
\begin{itemize}
\item Damaged certificates were rejected: multipliers with a reversed direction, a missing leaf, exchanged halves, a shifted $v$ and a missing direction cell in all cases that were tried. If one multiplier was changed by $5\%$, the result was still a valid proof in $88$ of $400$ trials, because Lemma~\ref{lem:cert} holds for all multipliers.
\item With the same certificate, the value $\rho=0.4712$ is rejected in all $48$ files of Case I-AB.
\item $66$ explicit functions $G\in\B$ were inserted into the inequalities of Sections~\ref{sec:const}--\ref{sec:caseone}, with $\rho$ replaced by a number larger than the numerical estimate of $\beta(G)$. For these functions the radius $d(c_0)$ of the empty disc of Lemma~\ref{lem:K} ranged from about $0.4716$ to about $0.5904$. This radius is at most $\beta(G)$, so it does not give an upper bound for $B$. In $99\,052$ evaluations no inequality was violated.
\item The positions of the singular points were moved directly to make the radius small, without using the certificate. The smallest radius found was $0.471305$.
\item $2\,148\,134$ random points of the parameter sets, many of them on the boundary, were all covered by the boxes.
\end{itemize}

\paragraph{Limits of the method.} When the three critical points are in the Ahlfors--Grunsky position, floating-point computations give about $0.4712$ for the smallest radius that the conditions of Section~\ref{sec:boxes} allow. So these conditions alone probably cannot prove $B\ge0.4713$.

\section{Relation to earlier work}\label{sec:prior}

The reduction to $\B$ is due to Landau~\cite{Landau}, the distortion theorem to Bonk~\cite{Bonk}, and the metric in Lemma~\ref{lem:ahlfors} to Ahlfors~\cite{Ahlfors}. According to~\cite{Wikstrom}, Chen and Gauthier~\cite{ChenGauthier} estimate $\Re F'$ from below by a function of the Taylor coefficients $a_2$ and $a_3$ of $F'$. Wikstr\"om~\cite{Wikstrom} finds estimates of this kind with linear programming over the Taylor coefficients of functions in $\B$. The certificates in the present paper follow that work: Lemma~\ref{lem:coeff} is Lemma~2.1 of~\cite{Wikstrom}, and Lemma~\ref{lem:cert} is a version of the certificate inequality \cite[Theorem~3.2]{Wikstrom} for complex coefficients, several points and derivatives. Such certificates are also used for Landau's constant in~\cite{WikstromLandau}. There a branch of the inverse function is continued along a ray up to its first singularity, a method that is attributed to Chen and Shiba. For locally univalent functions the lifted path then leaves every compact subset of the disc; this is related to our points of type B. As far as we can tell from their descriptions, the results that followed~\cite{Tanaka,Du,Zeng,Tiru,Zeng458} also divide the range of the first Taylor coefficients: $a_2$ and $a_3$, and for the bounds $0.4530$~\cite{Tiru} and $0.458$~\cite{Zeng458} also $a_4$. Different directions may then use different extremal functions, which costs accuracy. Bonk and Eremenko~\cite{BonkEremenko} consider, for the spherical metric, the largest disc on which a branch of the inverse function is defined, the singular points on its boundary and their convex hull. For functions without asymptotic values whose Bloch radius is less than $\pi/2$ this gives a covering by triangles whose vertices are critical points and whose circumscribed radius is at most the Bloch radius (\cite[Lemma~2.3]{BonkEremenko}, which goes back to an earlier paper of the same authors). The disc of Lemma~\ref{lem:K} is of the same kind.

The following parts were developed in this project, and we have not found them in the literature that we searched: the use of the positions of the singular points as parameters in a proof of a lower bound for Bloch's constant, the choice of the centre of the disc as a maximum point of $d(c)^2-|c|^2$, the two types of singular points with the additional variable $e$, the second empty disc with the centre $c(G)$, and the division into cells of directions. This does not mean that they do not exist elsewhere.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The method, the proof, the certificate, the programs, the tests and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code on 22 and 23 December 2026. One session developed the method and wrote the proof, the certificate and the programs \texttt{replay.py} and \texttt{verify2.c}. A separate session proved all lemmas again, wrote \texttt{ballcheck}, and tried to refute the result. It found a false sentence in the proof of Lemma~\ref{lem:cases}, a wrong estimate of rounding errors for \texttt{verify2.c} and a missing check of the input in \texttt{replay.py}. The conclusions were not affected, and all three points are corrected here. A third session coordinated the work, read the first version of the proof, evaluated all leaves with a further program in floating-point arithmetic, translated the comments and messages of the programs into English and wrote this text. A fourth session read a draft of this paper before it saw the original proof, compared the two, read all certificate files with a new program written from the draft and the list of root boxes, and ran the three programs on all certificate files. It found errors in the text of the draft, which are corrected here.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI, chose this problem from several candidates proposed by the AI system, set up and ran the research and verification sessions on a personal computer (the instructions for the sessions were drafted by the AI system), required that a result be verified by a separate session before publication, and decided to publish it.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematical argument personally. The claim that the theorem is correct rests on the written proof and on the programs, which anyone can read and run. The proof and its verification were produced by the same AI model, so errors that this model tends to overlook could have remained undetected. No mathematician has reviewed the paper so far. The original paper of Bonk could not be opened; this is why a proof of Theorem~\ref{thm:bonk} is included. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.

\appendix

\section{Format of the certificate files}\label{app:format}

All numbers are little-endian, and there is no padding. The description uses the names \texttt{u8}, \texttt{u16} and \texttt{f64} for unsigned integers with $8$ and $16$ bits and for double precision numbers.

\paragraph{Units.} Angles are integers with $2^{18}$ units in a full turn. The radius $|z|$ of a point of type A is $s/2^{20}$ with an integer $s$. The points $\zeta$ in Lemma~\ref{lem:cert} are $\zeta=(r/2048)\,e^{2\pi im/8192}$, and the directions $\gamma$ and $\phi$ are $2\pi g/8192$. The codes $0,1,2,3$ stand for $K=44,60,90,120$.

\paragraph{Boxes.} A box for a point of type A is $(s_a,s_b,\theta_a,\theta_b)$, and a box for a point of type B is $(\theta_a,\theta_b,\eps_a,\eps_b)$. The nominal angle ranges over $[\theta_a,\theta_b]$ and $[\theta_a+\eps_a,\theta_b+\eps_b]$, respectively. The first point has the position angle $0$. Its interval for the angle is $[0,0]$.

\paragraph{Files.} The files \texttt{c3\_AA\_*} belong to Lemma~\ref{lem:AA}, the files \texttt{c2\_AAA\_*}, \texttt{c2\_AAB\_*}, \texttt{c2\_ABB\_*} and \texttt{c2\_BBB\_*} to Case II, and the files \texttt{c1\_AB\_*} and \texttt{c1\_BB\_*} to Case I. Each file belongs to one root box. The number in the file name is the number of the root box, counted from $0$. The root boxes are obtained by dividing two of the coordinates. Let $\mathrm{cut}(a,b;n)$ be the division of $[a,b]$ into $n$ parts with the end points $a+\lfloor(b-a)i/n\rfloor$, let $N=2^{18}$, $S_0=605028$ and $S_1=692060$, and let $\delta_0$, $\delta_1$, $\delta_L$, $\alpha_{AB}$, $\alpha_{BB}$ and $E_0$ stand for the integers in the units above.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
files & first division & second division \\ \midrule
\texttt{c3\_AA} & $s_1$: $\mathrm{cut}(S_0,S_1;4)$ & $\theta_2$: $\mathrm{cut}(\delta_0,\delta_L;4)$\\
\texttt{c2\_AAA} & $\theta_2$: $\mathrm{cut}(\delta_0,\delta_1;9)$ & $\theta_3$: $\mathrm{cut}(N-\delta_1,N-\delta_0;9)$\\
\texttt{c2\_AAB} & $\theta_2$: $\mathrm{cut}(\delta_0,\delta_1;9)$ & $\theta_3$: $\mathrm{cut}(N-\delta_1-E_0,N-\delta_0+E_0;10)$\\
\texttt{c2\_ABB} & $\theta_2$: $\mathrm{cut}(\delta_0-E_0,\delta_1+E_0;10)$ & $\theta_3$: $\mathrm{cut}(N-\delta_1-E_0,N-\delta_0+E_0;10)$\\
\texttt{c2\_BBB} & $\theta_2$: $\mathrm{cut}(\delta_0-2E_0,\delta_1+2E_0;11)$ & $\theta_3$: $\mathrm{cut}(N-\delta_1-2E_0,N-\delta_0+2E_0;11)$\\
\texttt{c1\_AB} & $s_1$: $\mathrm{cut}(S_0,S_1;6)$ & $\theta_2$: $\mathrm{cut}(\alpha_{AB}-E_0,N/2+E_0;8)$\\
\texttt{c1\_BB} & $\eps_1$: $\mathrm{cut}(-E_0,E_0;4)$ & $\theta_2$: $\mathrm{cut}(\alpha_{BB}-2E_0,N/2+2E_0;8)$\\ \bottomrule
\end{tabular}
\end{center}
In \texttt{c3\_AA} the points $1$ and $2$ are $z_2$ and $z_3$ of Lemma~\ref{lem:AA}. The second division changes first when the number increases. The position angle of the first point is $0$, and all other coordinates have the full ranges $[S_0,S_1]$ and $[-E_0,E_0]$.

These boxes cover the parameter sets. In Case~II all gaps lie in $[\delta_0,\delta_1]$, in Case~I the gap lies in $[\alpha_{AB},N/2]$ or $[\alpha_{BB},N/2]$, and in Lemma~\ref{lem:AA} the difference of the arguments lies in $[\delta_0,\delta_L]$. The nominal angle of the first point is $0$ for type A and $\eps_1$ for type B, and every point of type B has $\theta=\alpha-\eps$ with $|\eps|\le E_0$. In \texttt{replay.py} and \texttt{replay1.py} the root boxes are produced by the functions \texttt{rootsAA}, \texttt{roots2} and \texttt{roots1}.

A file describes a binary tree, which is read with a stack. A division of the interval $[a,b]$ gives the halves $[a,m]$ and $[m,b]$ with $m=\lfloor(a+b)/2\rfloor$. They are put on the stack in this order, so the second half is processed first. If the first byte of a file is \texttt{D}, every box is replaced by the reduced box of Appendix~\ref{app:reduce} when it is taken from the stack. This is the case for $292$ of the $488$ files. The other files start directly with the first event.

\paragraph{Events.} For the box on top of the stack one of the following events is read. The numbers $i$ of the points and, below, the numbers $j$ of the rows are counted from $0$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
byte & data & meaning \\ \midrule
\texttt{P} & none & discard the box; it is empty or contains no interior point of the parameter set\\
\texttt{S} & \texttt{u8} $i$, \texttt{u8} $k$ & divide coordinate $k$ of point $i$ ($k=0$: $s$ or $\theta$; $k=1$: $\theta$ or $\eps$)\\
\texttt{L} & multipliers & leaf; in Case I the pair alone gives a contradiction\\
\texttt{V} & two \texttt{f64} & (Case I) choose $v$ and start the list of boxes for the fourth point\\ \bottomrule
\end{tabular}
\end{center}
The list for the fourth point consists of $18$ boxes of type A (the full range of radii, $[0,2^{18}]$ divided into $18$ parts), followed by $24$ boxes of type B ($[0,2^{18}]$ divided into $24$ parts, $|\eps|\le\langle15360\rangle$). A division of $[a,b]$ into $n$ parts has the end points $a+\lfloor(b-a)i/n\rfloor$. Boxes are taken from the end of the list until it is empty, and new boxes are appended in ascending order. The events are as follows.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
byte & data & meaning \\ \midrule
\texttt{z} & multipliers & only directly after \texttt{V}: contradiction for $u=w_1$\\
\texttt{l} & multipliers & leaf for the fourth point\\
\texttt{s} & \texttt{u8} $k$ & divide coordinate $k$ of the fourth point; $k=2$ divides the cell of directions\\
\texttt{d} & none & move the box to the beginning of the list\\
\texttt{q} & none & skip the box because $u=w_1$; requires \texttt{z}, type A and angles within $\delta_L$ of $0$\\
\texttt{f} & \texttt{u8} $n$ & divide the range of directions $[\alpha_{\min}-W,\alpha_{\max}+W]$ into $n$ cells\\
\texttt{o} & \texttt{u8} $i$, \texttt{u8} $k$ & divide the box of the pair; both halves keep $v$ and the remaining list\\
\texttt{O} & \texttt{u8} $i$, \texttt{u8} $k$ & divide the box of the pair and forget $v$ and the list\\ \bottomrule
\end{tabular}
\end{center}
In \texttt{f}, $[\alpha_{\min},\alpha_{\max}]$ is the range of the nominal angle of the current box of the fourth point. After \texttt{o} this box is still in the list, and a contradiction found with \texttt{z} remains valid for both halves. For \texttt{P} the programs check with integers that some defining inequality of the parameter set holds at no point of the box or only with equality. If the next event for one of the halves is not \texttt{P}, \texttt{L}, \texttt{S} or \texttt{V}, it refers to the last box of the inherited list.

\paragraph{Multipliers.} First come \texttt{u8} (code for $K$), \texttt{u16} $n_c$ and \texttt{u16} $n_r$. Then there are $n_c$ records (\texttt{u16} $r$, \texttt{u16} $m$, \texttt{u16} $g$, \texttt{f64} $\kappa$) for the points $\zeta$ and $n_r$ records (\texttt{u8} $t$, \texttt{u8} $j$, \texttt{u16} $g$, \texttt{f64} $y$) for the rows. For $t=2$ the row $j$ is one of the linear rows and $g=0$. For $t=3$ it is one of the disc rows, used in the direction $g$. All $\kappa$ and $y$ are nonnegative. Other values of $t$ are not allowed.

\paragraph{Numbering of the rows.} The tangents $k=0,\dots,4$ are those of Corollary~\ref{cor:tangent}. ``Three tangents'' means $k=1,3,4$. The \emph{linear rows} are: for all points in order the basic rows, then for all points in order the refined rows, then, if a cell of directions is given, $12$ further rows.
\begin{itemize}
\item Basic rows, type A (4): the bounds of Lemma~\ref{lem:boxA} for $\Re f(z^0)$, $-\Re f(z^0)$, $\Im f(z^0)$, $-\Im f(z^0)$.
\item Basic rows, type B (7): 1 of Lemma~\ref{lem:boxB} for the five tangents, then the two inequalities in 3.
\item Refined rows, type A (4): the two inequalities in 1 of Lemma~\ref{lem:fine}, then the two in 2.
\item Refined rows, type B (9): the two inequalities in 3 of Lemma~\ref{lem:fine} for $k=0$, then for $k=2$, then 4 for the five tangents.
\item Cell of directions (12): for each of the three tangents the first two inequalities in 2 of Lemma~\ref{lem:direction}, then the third one for $j=1$ and $j=2$. Here $\varphi_0=\lfloor(\varphi_a+\varphi_b)/2\rfloor$.
\end{itemize}
The \emph{disc rows} depend on the event.
\begin{itemize}
\item \texttt{L}: $|w_j-c_0|\le R$ for all points (one row for type A, three tangents for type B), then for each point of type B the inequality 2 of Lemma~\ref{lem:boxB} for the five tangents. The files \texttt{c3\_AA\_*} have no disc rows.
\item \texttt{z}: $|w_j-c_0|\le\rho$ for both points, $|\frac12(w_1-w_2')-v|\le R_4$ (three tangents), then 2 of Lemma~\ref{lem:boxB} for the point of type B.
\item \texttt{l}: $|w_j-c_0|\le\rho$ for the two points of the pair, $|w_4-c(G)|\le R_4$ (three tangents, the same tangent for all points of type B; only one row if there is no point of type B), then 2 of Lemma~\ref{lem:boxB} for all points of type B.
\end{itemize}

\paragraph{Table of constants.} In \texttt{constants.json} the entry \texttt{P} has $43$ rows $[2^{20}s_k,\Ph,\Qh,\Fh]$, \texttt{F1R1} is $\Fh_1$, and \texttt{devA\_deg} is the angle in 1 of Lemma~\ref{lem:angles}. In \texttt{constants\_cert.json} the list \texttt{bounds} contains $527$ certificates with $K=60$: $525$ for the entries of the table, and two (\texttt{devA} and \texttt{ReG}) for 1 and 2 of Lemma~\ref{lem:angles}. Complex numbers are stored as pairs of the real and the imaginary part. An entry consists of the order \texttt{d} of the derivative, the radius \texttt{s}, a direction \texttt{dir}, the multiplier \texttt{nu} of $f(s)$ (or an empty list) and the records $[r,m,g,\kappa]$ in \texttt{cls}. Lemma~\ref{lem:cert} with the multiplier $-\text{\texttt{dir}}$ of $D_df(s)$ and the multiplier \texttt{nu} of $f(s)$ gives $\Re(\text{\texttt{dir}}\cdot D_df(s))\le M+|\text{\texttt{nu}}|\,|f(s)|$, where $-M$ is the right-hand side in that lemma. The names \texttt{P+}, \texttt{P-} and \texttt{Q}, followed by $2^{20}s_k$, stand for the directions $-1$, $1$ and $i$ of $f'(s_k)$. The name \texttt{F}, followed by $2^{20}s_k$ and a number $j=0,\dots,8$, stands for the direction $e^{2\pi ij/16}$ of $f''(s_k)$, and \texttt{F1}, followed by $j$, for the same direction of $f'(R_1)$; the other seven directions follow by complex conjugation. For \texttt{devA} and \texttt{ReG} the directions of $G(R_1)$ are $-ie^{-i\cdot5.5^\circ}/R_1$ and $-1/R_1$, and the claim is $M<0$. The list \texttt{lemE} contains the $14$ certificates for 3 of Lemma~\ref{lem:angles}, also with $K=60$. There $[\text{\texttt{ea}},\text{\texttt{eb}}]$ is the interval for $\eps$, $[\text{\texttt{c1}},\text{\texttt{c2}}]$ is the interval for $\arg f(z')$, both in the units above, and \texttt{mu} contains the multipliers of the four conditions $\arg G\ge\text{\texttt{ea}}$, $\arg G\le\text{\texttt{eb}}$, $\arg f\ge\text{\texttt{c1}}$ and $\arg f\le\text{\texttt{c2}}$ at the point $R_1$. The entry \texttt{lemS} is not used by any program.

The numbers \texttt{dir} are rounded. The program \texttt{ballcheck} uses the exact directions instead. The program \texttt{replay.py} adds $1000$ times the distance between the stored and the exact direction. This is enough, since $|f'(z)|\le\sum_{k\ge2}kA_kR_1^{k-1}<63$ and $|f''(z)|\le\sum_{k\ge2}k(k-1)A_kR_1^{k-2}<603$ for $|z|\le R_1$. For \texttt{devA} and \texttt{ReG} the factor is $2$, and $|G(R_1)|\le\artanh R_1<1$. The program \texttt{verify2.c} checks that the distance is at most $10^{-13}$ and requires a margin of $10^{-9}$.

\section{Reduction of boxes}\label{app:reduce}

The reduction uses only necessary conditions for the parameter set. All operations are integer operations, and roundings enlarge the box. For a point with the nominal angle $\alpha$ let $\mathrm{clip}(l,u)$ be the following operation. For type A replace $[\theta_a,\theta_b]$ by its intersection with $[l,u]$. For type B replace $\eps_a$ by $\max(\eps_a,l-\theta_b)$ and $\eps_b$ by $\min(\eps_b,u-\theta_a)$, and then $\theta_a$ by $\max(\theta_a,l-\eps_b)$ and $\theta_b$ by $\min(\theta_b,u-\eps_a)$. If an interval becomes empty, the box contains no point of the parameter set. Write $[\alpha_j^-,\alpha_j^+]$ for the current range of $\alpha_j$ and $N=2^{18}$.
\begin{enumerate}
\item For neighbouring points $i,i+1$ of type A, use $s_i\le s_{i+1}$: replace the lower end for $i+1$ by the maximum of the two lower ends and the upper end for $i$ by the minimum of the two upper ends.
\item Do the following twice.
\begin{enumerate}[label=(\alph*)]
\item For each condition $l\le\alpha_j+o-\alpha_i\le u$ on a gap, first apply $\mathrm{clip}(\alpha_i^-+l-o,\ \alpha_i^++u-o)$ to point $j$ and then $\mathrm{clip}(\alpha_j^-+o-u,\ \alpha_j^++o-l)$ to point $i$. In Case II the conditions are taken in the order $(i,j)=(1,2),(2,3),(3,1)$ with $o=0,0,N$ and the ranges from Lemma~\ref{lem:cases}. In Case I there is one condition with $(i,j)=(1,2)$, $o=0$ and the range $[\alpha_{AB},N/2]$ or $[\alpha_{BB},N/2]$.
\item For ABB, apply $\mathrm{clip}(-\infty,N-\alpha_3^-)$ to point $2$ and then $\mathrm{clip}(-\infty,N-\alpha_2^-)$ to point $3$.
\item For BBB, apply
\begin{align*}
&\mathrm{clip}\bigl(\max(\lfloor(\alpha_1^-+\alpha_3^-)/2\rfloor,\ 2\alpha_1^-+N-\alpha_3^+),\ \infty\bigr)\text{ to point }2,\\
&\mathrm{clip}\bigl(2\alpha_1^-+N-\alpha_2^+,\ 2\alpha_2^+-\alpha_1^-\bigr)\text{ to point }3,\\
&\mathrm{clip}\bigl(-\infty,\ \min(2\alpha_2^+-\alpha_3^-,\ \lceil(\alpha_2^++\alpha_3^+-N)/2\rceil)\bigr)\text{ to point }1 .
\end{align*}
\end{enumerate}
\end{enumerate}
The current ranges are updated after every step. The conditions in (b) are $\alpha_2+\alpha_3\le N$, and those in (c) say that the gap between points $1$ and $2$ is the largest one.

\end{document}